\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[a4paper,hmargin=25mm,vmargin=24mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\title{Unit directions and additive colourings of a reflected heptagon module}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{29 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We classify all unit vectors in a tower of fractional cyclotomic ideals associated with the heptagon construction of Haugland and the 449-vertex graph of Heule and Przybocki. The first reflected module has 126 oriented unit directions. Its least number of additive colours is six. The infinite graph restricted to the 98 directions actually used by the 449-vertex graph has chromatic number five. Starting from the 84 original directions, any fourteen further antipodal pairs permit an additive five-colouring. We determine all twenty-one sets of fifteen pairs which first obstruct such a colouring.
\end{abstract}

\section{Unit vectors at every denominator level}
Put \(\xi=e^{\pi i/21},\ \zeta=\xi^6,\ \omega=\xi^{14},\ O=\Z[\xi]\), and let \(\pi_7=1-\zeta,\ U=\langle\xi\rangle,\ M_h=\pi_7^{-h}O\) for integers \(h\ge0\). The unit-distance graph of a subset of \(\mathbb C\) joins pairs at distance one. We call a colouring \emph{additive} if it is a homomorphism to a finite abelian group which separates the endpoints of every edge.

Haugland \cite{h} constructs a seed from the seven rotations of the three points
\[
 P=(\zeta^4-\zeta^{-4})^{-1},\qquad Q=\omega/(\zeta-\zeta^{-1}),\qquad
 R=\omega^2/(\zeta^2-\zeta^{-2}).
\]
The segment \(PQ\) has length one. By the seed's arc table its oriented differences of length one form \(U\cup\delta U\), where \(\delta=Q-P\). Reflection adds \(\delta^{-1}U\), since \(\bar\delta=\delta^{-1}\). Both identifications can also be checked by taking the pairwise differences of the 21 points in the cyclotomic power basis. Heule and Przybocki used the reflected directions in the growth construction leading to their 5-chromatic graph \(G_{449}\) \cite{hp}.
\begin{theorem}
The unit vectors of \(M_h\) are precisely \(\coprod_{k=-h}^h\delta^k U\). The additive group generated by the reflected directions is \(M_1\).
\end{theorem}
\begin{proof}
\(O=\Z[\zeta,\omega]\) is the full ring of integers. The compositum has degree twelve, and \(1,\omega\) is a \(\Z[\zeta]\)-basis. Consequently
\[
 O/(\pi_7)=\F_7[X]/(X^2+X+1)\cong\F_7\times\F_7
\]
with \(X=2,4\) on the two factors. Thus \((\pi_7)=\mathfrak p\bar{\mathfrak p}\) with both multiplicities one, and conjugation exchanges the factors. For \(a=1,2,4\), the quotient \((\zeta^a-\zeta^{-a})/\pi_7\) is a unit: up to a root of unity it is \((1-\zeta^{2a})/(1-\zeta)\), of norm one. Its residue is \(-2a\). Hence \(\pi_7\delta\) is integral and reduces to \(1/8-\omega/2\). This vanishes in the \(2\)-factor and is nonzero in the \(4\)-factor. At the latter prime \(v_{\bar{\mathfrak p}}(\delta)=-1\), and \(\delta\bar\delta=1\) then gives \(v_{\mathfrak p}(\delta)=1\). Away from the pair both valuations are zero.

For \(\alpha\in M_h\) of modulus one, \(\alpha\bar\alpha=1\) is a field identity. Away from \(\pi_7\) the two valuations in this product are nonnegative and therefore zero. At the primes above \(\pi_7\) they are \(k,-k\), with \(|k|\le h\). Thus \(\alpha/\delta^k\) is an algebraic integer unit. Every embedding commutes with conjugation. All its conjugates have absolute value one, so by Kronecker's theorem it is a root of unity. The roots of unity in \(\mathbb Q(\zeta_{21})\) are precisely \(U\). Conversely each listed vector has the required modulus and valuations, and the valuations distinguish the cosets.

The integral span of the three direction orbits is closed under \(\xi\); it is the ideal \((1,\delta,\delta^{-1})\). Its valuations are \(-1,-1\) at the two primes and zero elsewhere, giving \(M_1\). More generally, for finite nonempty \(J\subset\Z\), the span of \(\bigcup_{j\in J}\delta^jU\) has valuations \(\min J,-\max J\). Its unit vectors comprise exactly the orbits with exponents from \(\min J\) to \(\max J\).
\end{proof}
The use of conjugate prime factors for cyclotomic coincidence rotations is classical \cite{pbr}. Here the difference \(Q-P\) and its valuations identify every denominator level for the given graph.

\section{The first reflected module}
\begin{theorem}\label{col}
The unit-distance graph on \(M_1\) has least additive colour-group order six, and admits a circular \((28,5)\)-colouring. Its ordinary chromatic number lies in \(\{5,6\}\). Starting with \(U\cup\delta U\), add the pairs \(\{\pm\delta^{-1}\xi^k\}\) indexed by \(I\subseteq\Z/21\). An additive five-colouring exists whenever \(|I|\le14\). At \(|I|=15\) exactly 21 choices obstruct all such colourings: their complements are the unions of two residue classes modulo seven. For the 98 oriented directions used by \(G_{449}\), the chromatic number of the infinite graph is five.
\end{theorem}
\begin{proof}
For \(z\in M_1\) write \(\pi_7z=\sum_{j=0}^{11}a_j\xi^j\) and take a dot product with the coefficients \(a_j\). The weights
\[
 \begin{split}
 (4,0,4,1,4,4,0,2,0,3,0,2)&\pmod6,\\
 (-11,2,9,-3,-10,2,9,-13,18,2,-2,15)&\pmod{28}
 \end{split}
\]
give residues \(1,\ldots,5\) and residues in \([5,23]\), respectively, on the 126 directions. In the second case this is the edge condition for the circular complete graph \(K_{28/5}\). These tests use the 42 rotations of the three generators \(\pi_7,\pi_7\delta,\pi_7\bar\delta\), reducing powers by
\(\Phi_{42}=X^{12}+X^{11}-X^9-X^8+X^6-X^4-X^3+X+1\).

Any colour group of order five is the additive group of \(\F_5\). A character on \(M_1\) is determined by its restriction to \(O\), and every such restriction extends since \([M_1:O]=49\) is prime to five. Avoiding zero on \(U\) requires \(f(1),\ldots,f(\xi^{11})\ne0\); normalize \(f(1)=1\). Of the \(4^{11}\) candidate tuples, the numbers which avoid zero on \(U\), then on \(U\cup\delta U\), then on the full reflected union are \(358071,1890,0\), respectively. To reproduce these counts, generate \(f(\xi^k)\) by the recurrence \(\Phi_{42}\) and test the rotated integer coefficient vectors for \(7\delta,7\bar\delta\); multiplication by seven preserves nonvanishing modulo five. An independent enumeration computes the rational coefficients first and reduces the matrices modulo five. Negation cuts each orbit test to 21 representatives. Groups of order at most four are excluded by the embedded \(G_{449}\) and its published non-four-colourability certificate \cite{hp,data}.

For each of the 1890 remaining characters record \(B_f=\{k:f(\bar\delta\xi^k)=0\}\). An index set \(I\) permits precisely those \(f\) for which \(B_f\subseteq I^c\). Start by counting each exact mask \(B_f\); for each coordinate add the count of a mask without that coordinate to the mask with it. After 21 coordinates this yields all \(2^{21}\) subset counts. The two implementations check the minimum and the complete list of minimizers in the statement.

The reflected indices actually used by \(G_{449}\) are \(I=\{0,3,\ldots,18\}\). The computation gives 420 normalized characters on these directions, one of which is
\[
 (f(\xi^j))_{j=0}^{11}=(1,1,1,1,2,1,1,3,3,4,4,3).
\]
Use the \emph{unscaled} coordinates of \(z\) here, reducing powers of seven in their denominators modulo five. This colours all translates of the 98 steps. The embedded finite graph supplies the matching lower bound. The remaining 28 directions are present in the full unit-distance graph of \(M_1\).
\end{proof}

\section{Reduction modulo a prime above five}
Modulo five, \(\Phi_{42}\) factors into two distinct sextics, giving two maps onto \(\F_{5^6}\). In either quotient all 126 directions have distinct nonzero images. For a nontrivial additive character indexed by \(a\in\F_5^6\), let \(c_i\) count directions \(v\) with \(a\cdot v=i\) in a power basis. Antipodal symmetry gives \(c_i=c_{5-i}\) for \(1\le i\le4\). The adjacency eigenvalue is
\[
 \tfrac12(2c_0-c_1-c_2+(c_1-c_2)\sqrt5).
\]
Evaluating all 15624 nontrivial characters with the two irreducible polynomial relations gives least eigenvalue \(-9-5\sqrt5\) in each quotient. The checker compares the surds by integer squaring and verifies attainment. The Hoffman ratio bound gives chromatic number at least \(1+126/(9+5\sqrt5)>7\), hence at least eight. The ordinary chromatic number of the full infinite graph remains five or six.

\paragraph{Proof and computation.}
The supplied Python and C++ programs independently enumerate the normalized five-colour characters. Lean checks the three explicit colour maps on translates of the indicated coordinate steps. The link to the complex plane and the unit-vector classification use the ideal calculation above. The finite graph and its SAT lower bound are due to Heule and Przybocki. Chengyi Fang initiated, funded and directed the research and is the contact for corrections. AI systems derived and checked the arguments, wrote the verification programs and prepared the manuscript. The sponsor has not independently checked the proofs.

\end{document}